\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\hypersetup{pdftitle={Hypergeometric radial moments on algebraic tori},pdfauthor={Christopher D. Long}}
\title{Hypergeometric radial moments on algebraic tori}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We average a polynomial in one radial variable and several Laurent variables by taking the angular constant term and assigning moments to radial powers. Suppose the ratio of consecutive moments is a rational function with numerator degree greater than denominator degree and with no zeros or poles at nonnegative integers. We prove that eventual vanishing on powers is equivalent to strict separation of the angular weights from zero. The kernel is therefore a Mathieu--Zhao subspace in every torus rank. When the angular hull contains zero and the denominator parameters are rational, we obtain nonzero moments at indices $kp^{t+1}$ for a positive-density set of primes, where $t$ is the denominator degree. We also treat a class of ratios of negative degree difference and recover the two-variable Gaussian result.
\end{abstract}

\section{Radial moments and angular support}
For a Laurent polynomial, extracting the constant term is the same as averaging on a compact torus. Duistermaat and van der Kallen \cite[p.~222]{dvdk} showed that if every positive power has zero average, the exponents lie strictly on one side of a hyperplane through zero. We ask when this conclusion survives a second averaging operation in a polynomial variable.

The distinction matters even for familiar probability measures. An exponential radial law preserves the conclusion \cite{torus}, whereas the uniform law on an interval can destroy even eventual vanishing after multiplication by a fixed polynomial \cite{xz}. This question belongs to the study of Mathieu subspaces and integration functionals \cite{mz,zhao}. Our argument works with the moments themselves and allows complex coefficients throughout.

Write $A=\C[u,z_1^{\pm1},\ldots,z_r^{\pm1}]$, $r\ge0$, and let
$\Omega(F)$ be the set of exponents of $z$ with nonzero polynomial coefficient in $F$. Use the empty convex hull for $F=0$. Put
\[
 L(u^nz^\mu)={\bf1}_{\mu=0}M_n,\qquad
 M_n=c^n\frac{\prod_{i=1}^s(\alpha_i)_n}{\prod_{j=1}^t(\beta_j)_n},
 \qquad (a)_n=\prod_{\ell=0}^{n-1}(a+\ell).
\]
Here $c\ne0$ and all parameters avoid $\Z_{\le0}$. No measure representation is required. A subspace is Mathieu--Zhao here if membership of all positive powers of $F$ implies membership of $GF^m$ for every fixed $G$ and all sufficiently large $m$. Substituting $cu$ for $u$ reduces to $c=1$.

\begin{theorem}\label{main}
If $s>t$, the following conditions are equivalent:
\begin{enumerate}
\item $L(F^m)=0$ for all sufficiently large $m$.
\item $L(F^m)=0$ for all $m\ge1$.
\item $0\notin\conv\Omega(F)$.
\end{enumerate}
Under these conditions $L(GF^m)=0$ eventually for every $G\in A$, so $\ker L$ is a Mathieu--Zhao subspace. Otherwise there exist $k,E\ge1$ and a positive-density set of primes on which $L(F^{kp^E})\ne0$. If every $\beta_j$ is algebraic one can take
\[
 E=1+\sum_{j=1}^t[\Q(\beta_j):\Q].
\]
In particular $E=t+1$ suffices for rational denominator parameters.
\end{theorem}

The case $M_n=n!$ and the lowest-face argument are from \cite{torus}. In particular the Gaussian application below is a known consequence, also obtained by Wilson \cite[Theorem~1]{wilson}. Our concern here is divisibility in the presence of denominators. For the general arithmetic of Pochhammer valuations see \cite{q}. For instance $(1)_n^2/(1/2)_n$ has valuation $-1$ at $n=(p+1)/2$ for each odd prime $p$. For $F=1+u$, the corresponding binomial coefficient in $F^p$ has valuation exactly one. Thus this term survives reduction, and the lowest term alone cannot be read off by discarding every other summand. Raising to a higher prime power supplies extra divisibility near the face. Farther away we use the excess numerator degree.

\section{Two reductions}
If the weights are strictly separated from zero, some linear functional is at least one on them. For $F\ne0$ and $G\ne0$ it is positive on the support of $GF^m$ as soon as $m$ exceeds the negative of its minimum on $\Omega(G)$. The zero cases are immediate.

Suppose now $0\in\conv\Omega(F)$. In the Newton polytope of $F$ choose the lowest point $(d,0)$ above weight zero. Linear programming duality gives a vector $\lambda$ with $n+\lambda\cdot\mu\ge d$ on the support (minimize the average degree among convex combinations of weight zero). This also works on the boundary of the projected polytope. The equality terms $H$ project to weights whose hull contains zero. They have distinct weights since equality determines $n$ from $\mu$. By Duistermaat--van der Kallen \cite{dvdk}, $\CT_z H(1,z)^k\ne0$ for some $k\ge1$. Thus for $R=F^k$,
\[
 D=kd\in\Z_{\ge0},\qquad C=[u^Dz^0]R\ne0,\qquad
 n+\lambda\cdot\mu\ge D\quad ((n,\mu)\in\operatorname{supp}R).
\]
Indeed every balanced product of $k$ equality terms has degree $kd$, and no other product contributes there. The highest point works identically with the inequality reversed.

We may work with algebraic data. To see this, take the finitely generated $\overline{\Q}$-algebra of the coefficients and parameters inside $\C$, adjoining inverses of $C$ and all original nonzero coefficients. Its complex point can be approximated by algebraic points. Explicitly, take a transcendence basis of its fraction field over $\overline{\Q}$, express the generators rationally using a primitive element, and vary the basis near its given values. The simple root defining the primitive element varies analytically, and finitely many denominators stay nonzero. Substitution of nearby algebraic values preserves all relations by the minimal polynomial. The forbidden parameter set is closed and discrete, so it can be avoided simultaneously. Already algebraic data stay fixed. For each $m$ a vanishing moment remains zero by clearing its denominators. Thus \emph{one} such specialization transfers every nonvanishing witness back to the original data.

\section{Prime powers and denominator losses}
Take a number field containing the specialized data. Use sufficiently large primes splitting completely in its normal closure, a positive-density set by Chebotarev \cite[Theorem~25.9 and the discussion following it]{cheb}. Work at a place over $p$, with valuation $v(p)=1$, so the parameters lie in $\Z_p$, the coefficients are integral and $C$ is a unit. Only finitely many exceptions are needed. Write $q=p^E$.

\begin{lemma}\label{coeff}
For $h>0$ the coefficient $b_h=[u^{qD+h}z^0]R^q$ has
$v(b_h)\ge\max(0,E-v_p(h))$, and $b_0\equiv C^q\bmod p$.
The same bound holds with $-h$ in place of $h$.
\end{lemma}
\begin{proof}
Apply $u\partial_u$ to $R^q$. Each coefficient of the derivative is divisible by $q$, so $(qD\pm h)b_{\pm h}$ and hence $h b_{\pm h}$ are divisible by $q$. Frobenius gives the assertion at zero.
\end{proof}

\begin{lemma}\label{block}
Let $a_1,\ldots,a_S,b_1,\ldots,b_T$ be fixed algebraic parameters with $b_j\notin\Z_{\le0}$, integral at the chosen split primes. Put $B=\sum_j[\Q(b_j):\Q]$, $E=B+1$. Fix $J\in\Z$ and $U\in\Z_{\ge1}$. Assume $J\ge0$ or every $b_j$ is nonintegral. Put
\[
 T_h=\frac{\prod_i(qJ+a_i)_h}{\prod_j(qJ+b_j)_h}.
\]
If $S>T$, then for all sufficiently large such primes and $1\le h\le Uq$,
\[
 v(T_h)+\max(0,E-v_p(h))>0 .
\]
\end{lemma}
\begin{proof}
For $T=0$, all products are integral and a full block of $p$ factors hits zero modulo $p$. Assume $T>0$. For a fixed algebraic $b$ of degree $d$, clearing a fixed integer denominator and taking the absolute field norm gives
\[
 v(b+n)\le \log_p(K_b(1+|n|)^d)\qquad(b+n\ne0)
\]
for integral $n$ and large good primes. Indeed the nonzero integer norm is divisible by $p^{v(b+n)}$. Throughout $0\le\ell<Uq$ we therefore have $v(qJ+b+\ell)\le Ed$ for large $p$, by integrality of the valuation. The hypotheses exclude zeros in the denominator. A zero numerator gives valuation $+\infty$.

At each level $p^i$ an interval of length $h$ has either $\lfloor h/p^i\rfloor$ or $\lceil h/p^i\rceil$ hits for each parameter. Thus
\[
 v(T_h)\ge (S-T)\lfloor h/p\rfloor-EB.
\]
Here we sum the common floor counts at all levels and charge at most one extra hit per denominator per active level. Hence $h\ge Lp$, $L=EB+1$, is settled.

If $h<Lp$, the norm estimate at $\ell$ gives $v(b+\ell)\le d<E$ for large $p$, so adding $qJ$ leaves this valuation unchanged. The same count gives
$v(T_h)\ge(S-T)\lfloor h/p\rfloor-B$.
For $h<p$ the coefficient contributes at least $E$ to the bound. For $p\le h<Lp<p^2$ it contributes at least $E-1=B$, and the floor term is positive.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
By the supporting inequality,
\[
 \frac{L(R^q)}{M_{qD}}= b_0+\sum_{h=1}^{Uq} b_h\frac{M_{qD+h}}{M_{qD}},
 \qquad U=1+\deg_u R .
\]
Use Lemma \ref{block} with $J=D$ and the parameters of $M$. Lemma \ref{coeff} makes every summand after $b_0$ zero modulo $p$. The unit $b_0$ proves the claim.
\end{proof}

\section{Factorial weights and Gaussian moments}
For $t=0$ the successive ratio is polynomial. This includes $(\alpha)_n$, products of such factors and $(kn)!$ for fixed positive integral $k$. For real $\alpha>0$ the first sequence is realized by the density $u^{\alpha-1}e^{-u}/\Gamma(\alpha)$ on $(0,\infty)$. Products of moments still use a single radial exponent.

\begin{corollary}\label{fac}
For $M_n=n!$, if $0\in\conv\Omega(F)$, then for some $k\ge1$ one has $L(F^{kp})\ne0$ for every sufficiently large prime $p$.
\end{corollary}
\begin{proof}
After specialization, reduce at any place over a sufficiently large rational prime. Splitting is unnecessary. The ratio $(pD+h)!/(pD)!$ is integral and is divisible by $p$ for $h\ge p$. For $0<h<p$ the coefficient vanishes modulo the place by Frobenius, and the term at zero is a unit. Transfer back as before.
\end{proof}

\begin{corollary}[Gaussian moments in two dimensions]\label{gauss}
Let $X,Y$ be independent standard real Gaussians. Write $Z=(X+iY)/\sqrt2$ and $W=(X-iY)/\sqrt2$. For a nonzero complex polynomial $P$, eventual vanishing of $\E[P^m]$ is equivalent to all weights $a-b$ of its monomials $Z^aW^b$ having the same strict sign. In that case $\E[QP^m]=0$ for each nonzero polynomial $Q$ whenever $m>\deg Q$.
\end{corollary}
\begin{proof}
In polar coordinates $ZW$ has the exponential law of mean one and the angle is independent and uniform. Thus $\E[Z^aW^b]=a!\,\mathbf1_{a=b}$. The substitution $Z=z$, $W=uz^{-1}$ sends the monomial to $u^bz^{a-b}$, preserving distinctness and realizing exactly the factorial functional. Apply Theorem~\ref{main} in rank one. All weights in $Q$ have magnitude at most $\deg Q$, proving the bound.
\end{proof}
This gives the two-dimensional cases of \cite[Conjectures~1.1 and~5.1]{devz}. Indeed, the substitution $(Z,W)\mapsto(tZ,t^{-1}W)$, or its inverse, takes $P$ into $t\C[t,Z,W]$ and preserves $2ZW=X^2+Y^2$. The case $P=0$ is immediate. The two-dimensional restriction is essential for this Gaussian conclusion \cite{counter}.

\section{Other degree differences}
\begin{corollary}
For $s<t$ the equivalence, Mathieu property and prime-power nonvanishing of Theorem~\ref{main} hold if no $\alpha_i$ is a positive integer, with $E=1+\sum_i[\Q(\alpha_i):\Q]$ when the $\alpha_i$ are algebraic.
\end{corollary}
\begin{proof}
Use the highest face, preserving nonintegrality of the $\alpha_i$ in specialization. Now $0\le h\le qD$ and
\[
 \frac{M_{qD-h}}{M_{qD}}=(-1)^{(t-s)h}
 \frac{\prod_j(1-\beta_j-qD)_h}{\prod_i(1-\alpha_i-qD)_h}.
\]
Apply Lemmas \ref{coeff} and \ref{block} with $J=-D$ and $U=D+1$. For $D=0$ only the unit term occurs.
\end{proof}

\begin{corollary}
Suppose $b$ of the denominator parameters are algebraically independent over the field generated over $\Q$ by all remaining parameters, and $s>t-b$. Then the equivalence, Mathieu property and prime-power nonvanishing in Theorem~\ref{main} hold. If the remaining denominator parameters are algebraic, use only those parameters in computing $E$. In particular, when $s=t\ge1$ a single such free denominator parameter suffices.
\end{corollary}
\begin{proof}
Denote these free parameters by $y$. Choose a transcendence basis over $\overline{\Q}$ for the field of the remaining parameters (after adjoining $\overline{\Q}$), append $y$, and extend to a basis for all data. In the specialization argument, the remaining parameters are simple algebraic branches depending only on the first group of basis coordinates. Specialize all basis coordinates except $y$ to nearby algebraic numbers. The remaining parameters are now algebraic and constant as $y$ varies locally, by continuity and the finite number of roots of their fixed defining polynomials.

Let $K$ be a finite Galois extension of $\Q$ containing those parameter values. Choose a quadratic field $H$ outside $K$, and specialize each coordinate of $y$ to a nearby element of $KH$ outside $K$. Such values are dense in $\C$ if $H$ is imaginary, which we may arrange since $K$ has only finitely many quadratic subfields. By Chebotarev a positive density of primes split completely in $K$ and are inert in $H$. At any place above such a prime each chosen value reduces outside $\mathbb F_p$ for large $p$: write it as $a+b'\sqrt{-d}$ with $a,b'\in K$, $b'\ne0$, $H=\Q(\sqrt{-d})$. All factors from these parameters are units. In the full field of coefficients discard the finitely many ramified and bad primes. The other parameters still lie in $\Z_p$ at these places, which is all the block count requires. Apply the lowest-face proof with just the $t-b$ remaining denominator parameters in Lemma \ref{block}.
\end{proof}

\section{Examples at degree difference zero}
At $s=t=1$ the counts alone do not decide the Mathieu property. For $(\alpha,\beta)=(1/2,1)$ substitute $u=(2+x+x^{-1})/4$. Its $n$th power has constant term $4^{-n}\binom{2n}{n}=M_n$. Thus $L$ is a torus constant term after substitution, and \cite{dvdk} gives the Mathieu property. In fact each nonzero coefficient polynomial in $u$ becomes a symmetric Laurent polynomial with nonempty support, so the convex hull of its $x$-exponents contains zero. This proves the same angular criterion.

For $(\alpha,\beta)=(1,2)$ we have uniform integration on $[0,1]$. Use the example of \cite{xz}
\[
 F=(1+z)(1-u-u/z),\qquad G=-z .
\]
Expansion and $\int_0^1u^j(1-u)^{m-j}\,du=1/((m+1)\binom mj)$ give
\[
 (m+1)L(F^m)=\sum_{j=0}^m(-1)^j\binom mj=0,\qquad
 (m+1)L(GF^m)=\sum_{j=1}^m(-1)^{j+1}\binom m{j-1}=(-1)^{m-1}.
\]
This works for $r\ge1$. Finally if $\alpha=\beta$, evaluation at $u=1$ followed by torus averaging is Mathieu by pullback, although $F=u-1$ violates the angular criterion. Thus a classification of kernels must distinguish these two properties.

The balanced case in general and negative degree difference with resonant numerator parameters remain outside the general argument. For instance with $\alpha_1=1$ the reversed denominator contains $-qD$ at the first step, which can consume all the derivative divisibility. This is an obstruction to this estimate alone.

\paragraph{Reproducibility.}
The \href{https://github.com/octonion/mathematics/blob/7fbd2116958377354f92c969f3c8dfac03f4aab4/gmc/hypergeometric/check.py}{exact regression script} checks translated blocks, a quadratic denominator at split primes, mixed weights in ranks one and two, and the uniform example. These finite calculations are independent of the general proof.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The earlier factorial manuscript records assistance from ChatGPT 5.6 Sol and review comments from Claude Fable 5. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Contact: \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup
\small\raggedright

\endgroup
\end{document}